\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=29mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,tikz,fancyhdr}
\definecolor{ink}{RGB}{18,60,89}
\usepackage[colorlinks=true,hyperfootnotes=false,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Bo Ning},
  pdftitle={A negative answer to Oxley's question on circuits and cocircuits}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}[theorem]{Question}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\F}{\mathbb F_2}
\title{\Large\bfseries A negative answer to Oxley's question\\[3pt] on circuits and cocircuits}
\author{Bo Ning}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\@title\par}%
    \medskip{\large\@author\par}
  \end{center}}
\makeatother
\renewenvironment{abstract}
  {\par\small\noindent\textbf{Abstract.}\enspace\ignorespaces}
  {\par}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{College of Cryptology and Cyber Science and College of Computer Science,
Nankai University\newline
38~Tongyan Road, Jinnan District, Tianjin~300350, China.\quad
\href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}}
\endgroup

\begin{abstract}
Oxley asked whether any two distinct elements of a $k$-connected
matroid lie on a circuit meeting each of $k-2$ prescribed cocircuits.
The case $k=2$ follows from Whitney's 1935 characterization of
connected matroids. Oxley proved the case $k=3$ in 1997.
We give a negative answer for $k=4$ by constructing a
$4$-connected binary matroid of rank $10$ on $19$ elements in which
every circuit through two specified elements meets exactly one of two
disjoint four-element cocircuits. We determine all $30$ unordered
$4$-separations of this matroid. We also construct $4$-connected
binary counterexamples of arbitrarily large girth and cyclic connectivity.

\smallskip
\noindent\emph{Keywords.} Binary matroid, circuit, cocircuit, connectivity.
\end{abstract}

\section{Introduction}
\begingroup
\setlength{\topsep}{4pt plus 1pt minus 1pt}

All graphs in this paper are finite and simple. Oxley's question
arose from a theorem of Dirac on cycles through prescribed vertices
and edges.

\begin{theorem}[Dirac~\cite{D}, see {\cite[Theorem~1]{G}} and {\cite[p.~267]{O}}]\label{dirac}
Let $G$ be a $k$-connected graph, where $k\ge2$.
\begin{enumerate}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item[\textup{(i)}] For any $k$ vertices of $G$, there is a cycle of
$G$ containing all of them.
\item[\textup{(ii)}] For any two distinct edges $e,f$ and any $k-2$
vertices of $G$, there is a cycle of $G$ containing $e,f$ and
all the prescribed vertices.
\end{enumerate}
\end{theorem}

Suppose a matching $F$ of size $k$ disconnects a $k$-connected graph
$G$. Since every nonempty cut has at least $k$ edges (Lemma~\ref{edge}),
$F$ is a bond, that is, a minimal nonempty cut. Every cycle meets $F$
evenly (Lemma~\ref{boundary}), so no cycle contains $F$ if $k$ is odd.
Lov\'asz and Woodall conjectured that this is the only obstruction.
We use Woodall's formulation.

\begin{conjecture}[Lov\'asz~\cite{Lo} and Woodall~{\cite[Conjecture~A]{Wo}}, see also {\cite[Conjecture~1.1]{LLN}}]\label{lw}
Let $F$ be a matching of size $k$ in a $k$-connected graph $G$, where
$k\ge2$. If $k$ is even or $G-F$ is connected, then some cycle contains $F$.
\end{conjecture}

\begin{theorem}[Kawarabayashi~{\cite[Theorem~2]{KK}}, see also {\cite[Theorem~1.2]{LLN}}]\label{kk}
Under the hypotheses of Conjecture~\ref{lw}, the edges of $F$ can
be covered by one cycle or two vertex-disjoint cycles.
\end{theorem}

Following Li, Liu and Ning~\cite{LLN}, we call a cycle \emph{good}
for $F$ if it avoids both ends of every edge of $F$ that it omits.

\begin{theorem}[Li, Liu and Ning~{\cite[Theorem~1.3]{LLN}}]\label{lln}
Under the hypotheses of Conjecture~\ref{lw}, suppose that $k\ge3$.
If a good cycle contains at least $k/2$ edges of $F$, then some
cycle contains all of $F$.
\end{theorem}

As Li, Liu and Ning observed~\cite[p.~2]{LLN}, the two disjoint
cycles in Theorem~\ref{kk} are both good, since each avoids the
ends of all matching edges on the other. One contains at least
$k/2$ edges of $F$. Thus Theorem~\ref{lln} applies if $k\ge3$,
and Theorem~\ref{dirac}\textup{(ii)} settles the case $k=2$.

\begin{corollary}[Li, Liu and Ning~{\cite[Corollary~1.4]{LLN}}]\label{llncor}
Conjecture~\ref{lw} holds.
\end{corollary}

Denley and Wu replaced the $k-2$ prescribed vertices in
Theorem~\ref{dirac}\textup{(ii)} by bonds.

\begin{theorem}[Denley and Wu~\cite{DW}, see {\cite[Theorem~6(2)]{G}}]\label{bonds}
Let $G$ be a $k$-connected graph, where $k\ge2$. Given two distinct
edges $e,f$ and $k-2$ bonds of $G$, some cycle contains $e,f$ and
meets each of the bonds.
\end{theorem}

\endgroup

For $k\ge3$, Theorem~\ref{bonds} is the case $s=2$ of the
following result. The two edges may form a path of length two
or two vertex-disjoint paths of length one.

\begin{theorem}[Denley and Wu~{\cite[Theorem~2.1]{DW}}, as stated in {\cite[Theorem~1.3]{M}}]\label{dw}
Let $G$ be a $k$-connected graph, where $k\ge2$. Let $\mathcal P$
be a family of pairwise vertex-disjoint paths of positive length
in $G$, with $s$ edges in all. If $b\ge1$ and $s+b=k$, then for
any $b$ prescribed bonds of $G$ there is a cycle containing every
path in $\mathcal P$ and meeting each prescribed bond.
\end{theorem}

In the cycle matroid of a graph, the circuits are the edge sets of
cycles and the cocircuits are the bonds (Lemma~\ref{boundary}).
Thus Theorem~\ref{bonds} suggests a \emph{Dirac-type problem for
matroids}. Oxley~\cite[Theorem~1.1]{O}
proved the case $k=3$. This result appears as Exercise~6 in
Section~8.7 of the second edition of Oxley's \emph{Matroid Theory}%
~\cite[p.~336]{B}.

Immediately after Corollary~2.17 in his 1997 paper~\cite[p.~271]{O},
Oxley asked whether his theorem extends to $k$-connected matroids
for $k\ge4$. We follow Mayhew~\cite[Problem~1.1]{M} in stating
the question for all $k\ge2$.

\begin{question}[Oxley]\label{question}
Let $M$ be a $k$-connected matroid, where $k\ge2$. Given distinct
elements $e,f$ of $M$ and $k-2$ cocircuits of $M$, is there a
circuit containing $e,f$ and meeting each of these cocircuits?
\end{question}

The cases $k=2$ and $k=3$ follow from the next two theorems.

\begin{theorem}[Whitney~{\cite[Theorem~19, p.~521]{Wh}}, see also {\cite[p.~267]{O}} and {\cite[Proposition~4.1.3]{B}}]\label{connected}
Any two distinct elements of a connected matroid lie on a common circuit.
\end{theorem}

\begin{theorem}[Oxley~{\cite[Theorem~1.1]{O}}]\label{three}
In a $3$-connected matroid, given two distinct elements and a cocircuit,
there is a circuit containing both elements and meeting the cocircuit.
\end{theorem}

A matroid is \emph{regular} if it is representable over every field.
Mayhew proved the following result for all $k\ge2$.

\begin{theorem}[Mayhew~{\cite[Proposition~1.6 and Theorem~1.7]{M}}]\label{reg}
Question~\ref{question} has an affirmative answer for regular matroids.
\end{theorem}

We show that the answer is negative for $k=4$, even for binary
matroids, that is, matroids representable over $\F$.

\begin{theorem}\label{small}
There is a $4$-connected binary matroid $M$ of rank $10$ on $19$ elements
with two disjoint four-element cocircuits $D_1,D_2$ and distinct elements
$e,f$ outside their union such that every circuit containing $e,f$ meets
exactly one of $D_1,D_2$.
\end{theorem}

In this example exactly $36$ circuits contain $e,f$, of which $18$
meet $D_1$ and $18$ meet $D_2$ (Corollary~\ref{count}). We also
determine all $30$ unordered $4$-separations (Proposition~\ref{exact}).

The matroid in Theorem~\ref{small} has nine circuits of size four
(Lemma~\ref{smallcircuits}). We can make every circuit arbitrarily
long while keeping the prescribed cocircuits of size four.
The \emph{girth} of a matroid $M$ is the size of a smallest circuit.
Write $r_M$ for its rank function and $r(M)=r_M(E(M))$.
For $q\ge2$, a matroid $M$ with two disjoint circuits is
\emph{cyclically $q$-connected}~\cite[p.~328]{B} if
$r_M(X)+r_M(Y)-r(M)\ge q-1$ for every partition $(X,Y)$ of
$E(M)$ into two sets each containing a circuit.

\begin{theorem}\label{large}
For all integers $t\ge2$ and $q\ge4$, there is a $4$-connected, cyclically
$q$-connected binary matroid $M$ of girth at least $q$ with pairwise
disjoint four-element cocircuits $D_1,\ldots,D_t$ and distinct elements
$e,f$ outside their union such that every circuit containing $e,f$ meets
exactly one of $D_1,\ldots,D_t$.
\end{theorem}

Taking $t=2$ gives counterexamples to Question~\ref{question} for
$k=4$ with arbitrarily large girth and cyclic connectivity.

\section{Sketch of proofs}\label{sketch}

Let $t\ge2$. From a connected graph $H$ we form a graph $\Gamma$
by joining a new vertex $w$ to distinct vertices $v_0,\ldots,v_{2t}$
of $H$ by paths $wp_iv_i$ of length two, with distinct new internal
vertices $p_i$ (Figure~\ref{fig}). Let $P_i$ be the edge set of
$wp_iv_i$ and write $P_0=\{e,f\}$. A cycle through $e,f$ uses just
one other pair $P_i$, since it has degree two at $w$. It therefore
meets exactly one of the sets $D_j=P_{2j-1}\cup P_{2j}$,
$1\le j\le t$. But each $P_i$ is itself a bond of $\Gamma$, so
none of the $D_j$ is a cocircuit of the cycle matroid.

We use Seymour's graft construction~\cite[Section~10]{Sey} to
enlarge the binary cycle space of $\Gamma$ by one dimension.
Choose an even set $S$ of vertices containing all the $p_i$.
The additional members of the cycle space are the \emph{$S$-joins},
the edge sets whose vertices of odd degree are precisely those in $S$.
Each $S$-join contains exactly one edge of every $P_i$. Thus no
$P_i$ remains a cocycle, but the union of any two pairs is a
cocircuit (Lemma~\ref{cuttypes}). No $S$-join contains both $e$ and
$f$, and every cycle through them misses a whole pair. Hence these
cycles contain no $S$-join and are precisely the circuits through
$e,f$ in the resulting matroid $M$.

\medskip
\noindent\emph{Theorem~\ref{small}.}
Take $H=K_{3,3}$ and $t=2$. Let $S$ consist of the five $p_i$ and
the sixth vertex $z$ of $H$. An edge set has its graphic rank
unless it contains an $S$-join, in which case its rank drops by one.
The ten edges in the five pairs form a tree on all vertices except
$z$, so they contain no $S$-join. They form a basis of the rank-ten
matroid $M$.

To prove $4$-connectivity we first show that every cocircuit has
at least four elements. This settles the case in which one side
of a partition is independent. Suppose both sides contain circuits.
By parity at $w$, any two $S$-joins intersect (Lemma~\ref{intersect}).
Thus if one side contains an $S$-join, the other contains neither
an $S$-join nor a complete pair. On a side with neither, each edge
outside $H$ contributes one to the rank. It remains to consider
partitions with a complete pair on each side. Neither side then
contains an $S$-join, and we compute the ranks by counting the
components joined to $w$ by the complete pairs.
The equality cases give all $30$ unordered $4$-separations.

\medskip
\noindent\emph{Theorem~\ref{large}.}
Choose a $q$-connected graph $H$ of large girth with the $v_i$
at pairwise distance at least $q$. Every cycle of $\Gamma$ then
uses at least $q$ edges of $H$. Include in $S$ a set of $2q$
vertices of $H$ distinct from the $v_i$. Each has odd degree in
every $S$-join, so every $S$-join also uses at least $q$ edges
of $H$. Thus if both sides of a partition contain circuits,
each contains at least $q$ edges of $H$. Restricting to the
$q$-connected cycle matroid $M(H)$ gives the desired lower bound
of $q-1$ on the connectivity function. As in the first proof,
the cocircuit bound deals with independent sides.

\section{Preliminaries}\label{prelim}
We follow Oxley~\cite[Chapters~1 and~8]{B}. All matroids are finite.
Let $N$ be a matroid on $E$. Its circuits are its minimal dependent
sets, and its cocircuits are the circuits of the dual $N^*$.
The bases of $N^*$ are the complements of the bases of $N$
\cite[Sections~1.1 and~2.1]{B}. For $X\subseteq E$, put $Y=E-X$
and define
\[
 \lambda_N(X)=r_N(X)+r_N(Y)-r(N).
\]
A partition $(X,Y)$ is a $k$-separation if
$|X|,|Y|\ge k$ and $\lambda_N(X)\le k-1$. We use Tutte
connectivity, as in \cite[Section~1]{M}. Thus $N$ is $k$-connected
if and only if
\[
 \lambda_N(X)\ge\min\{k-1,|X|,|Y|\}\qquad(X\subseteq E).
\]

\begin{lemma}[{\cite[Proposition~2.1.9, Lemma~8.1.4 and Corollary~8.1.5]{B}}]\label{dual}
For every $X\subseteq E$ we have
\[
 r_{N^*}(X)=|X|+r_N(Y)-r(N),\qquad
 \lambda_N(X)=r_N(X)+r_{N^*}(X)-|X|=\lambda_{N^*}(X).
\]
\end{lemma}

For $A\subseteq E$, let $N|A$ denote the restriction of $N$ to $A$,
obtained by deleting $E-A$. Geelen, Gerards and Whittle~\cite[(5.3)]{GGW}
showed that deleting or contracting elements outside $X$ cannot
increase $\lambda_N(X)$ (see also \cite[Lemma~8.2.4(i)]{B}).
Their connectivity function is $\lambda_N+1$ in our notation.
We use the following form of the inequality, in which the deleted
set may meet both sides of the partition.

\begin{lemma}[Oxley~{\cite[Corollary~8.2.5]{B}}]\label{minor}
For any $A,X\subseteq E$,
\begin{equation}\label{eq:restrict}
 \lambda_{N|A}(X\cap A)\le\lambda_N(X).
\end{equation}
\end{lemma}

We identify sets with their characteristic vectors over $\F$, so
addition is symmetric difference. A cycle of a binary matroid is a
disjoint union of circuits, possibly empty. A cocycle is a cycle
of the dual.

\begin{lemma}[{\cite[Theorem~9.1.2 and Propositions~9.2.2, 9.2.4]{B}}]\label{space}
For a binary representation, the kernel is the cycle space of the
matroid and the row space is its cocycle space. The circuits and
cocircuits are the minimal nonempty supports in these two spaces,
respectively.
\end{lemma}

The next lemma applies to any partition with an independent side.

\begin{lemma}\label{indep}
Let $X$ be an independent set in a binary matroid $N$ whose
cocircuits all have size at least four. Then
$\lambda_N(X)\ge\min\{3,|X|\}$. If $|X|\ge4$ and
$\lambda_N(X)=3$, then $X$ is a four-element cocircuit.
\end{lemma}
\begin{proof}
Since $X$ is independent, Lemma~\ref{dual} gives
$\lambda_N(X)=r_{N^*}(X)$. Every set of at most three elements
is independent in $N^*$, which proves the inequality.
If $|X|\ge4$ and $r_{N^*}(X)=3$, every four-element subset of
$X$ is a cocircuit of $N$. If $|X|\ge5$, two of these cocircuits
can be chosen to have three elements in common. Their symmetric
difference has size two and contains a cocircuit by Lemma~\ref{space}
(see also \cite[Theorem~9.1.2(iii)]{B} applied to $N^*$), a
contradiction.
\end{proof}

\begin{lemma}[{\cite[Propositions~3.1.6 and~3.2.6]{B}}]\label{contract}
If $s$ is a nonloop of $N$ and $s\notin X$, then
$r_{N/s}(X)=r_N(X\cup\{s\})-1$.
In a vector representation, contraction of $s$ amounts to taking
the other columns modulo the line spanned by the column of $s$.
\end{lemma}

For a graph $G$, let $M(G)$ denote its cycle matroid. For
$F\subseteq E(G)$, let $\partial F$ be the set of vertices of odd
degree in $(V(G),F)$. For $A\subseteq V(G)$, write $\delta_G(A)$
for the cut consisting of the edges with exactly one end in $A$.

\begin{lemma}[{\cite[(1.3.8), Proposition~2.3.1 and Lemma~5.1.3]{B}}, {\cite[1.9.1--1.9.4, 1.9.6]{Di}}]\label{boundary}
The binary incidence matrix of $G$ represents $M(G)$ and maps
$F$ to $\partial F$. Its kernel consists of the edge sets with
empty boundary, and its row space consists of the cuts. The circuits
of $M(G)$ are the edge sets of cycles of $G$, and its cocircuits
are the bonds. Every cut is a disjoint union of bonds.

The rank of $F$ is the number of edges in a maximal forest of
$(V(G),F)$, or equivalently, $|V(G)|$ minus the number of components
of $(V(G),F)$, including isolated vertices. If $G$ is connected,
the image of its incidence matrix consists of all even subsets of
$V(G)$~\cite[Chapter~1, Exercise~47]{Di}.
\end{lemma}

\begin{lemma}[{\cite[Proposition~1.4.2]{Di}}]\label{edge}
Every nonempty cut of a $k$-connected graph has at least $k$ edges.
\end{lemma}

The girth of a graph is the length of a shortest cycle. We shall use
the following consequence of the formula for the connectivity of
a graphic matroid.

\begin{lemma}[Oxley~{\cite[Proposition~(1)]{OG}}, see also {\cite[Corollary~8.6.5]{B}}]\label{graphic}
Let $G$ be a $k$-connected graph on at least four vertices, where
$k\ge2$. If $G$ has girth at least $k$, then $M(G)$ is $k$-connected.
\end{lemma}

\section{The construction}\label{construction}
Let $t\ge2$ be an integer and let $H$ be a connected graph on at
least $2t+2$ vertices. Choose $2t+1$ distinct vertices
$v_0,\ldots,v_{2t}$ of $H$ and put $T=\{v_0,\ldots,v_{2t}\}$.
Obtain $\Gamma$ from $H$ by adding the vertices $w,p_0,\ldots,p_{2t}$
and the paths $v_ip_iw$, $0\le i\le2t$ (Figure~\ref{fig}). Write
\[
 a_i=v_ip_i,\qquad b_i=p_iw,\qquad P_i=\{a_i,b_i\},\qquad
 P=\bigcup_{i=0}^{2t}P_i.
\]
We prescribe the two edges $e=a_0$ and $f=b_0$ and the $t$ sets
$D_j=P_{2j-1}\cup P_{2j}$, $1\le j\le t$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.99cm,font=\small,
 dot/.style={circle,fill=black,inner sep=1.45pt},
 selected/.style={draw=ink,line width=1.4pt,line cap=round}]
 \filldraw[draw=black!42,fill=black!3,rounded corners=7pt]
 (5.25,-2.49) rectangle (9.8,2.49);
 \node at (9.25,1.98) {$H$};
 \coordinate (w) at (0,0);
 \foreach \i in {0,...,4}{
   \coordinate (p\i) at (3,{.65*(2-\i)});
   \coordinate (v\i) at (5.85,{2-\i});
   \draw[line width=.56pt] (w)--(p\i)--(v\i);
 }
 \draw[selected] (v0)--(p0)--(w)--(p3)--(v3);
 \draw[selected] (v0) .. controls (8.95,2) and (8.95,-1) .. (v3);
 \node[ink,anchor=west] at (8.22,.5) {$Q$};
 \node[dot,label=left:$w$] at (w) {};
 \foreach \i in {0,...,4}{
   \node[dot] at (v\i) {};
   \node[anchor=west,inner sep=1.8pt] at (5.92,{2-\i-.21}) {$v_{\i}$};
   \node[dot] at (p\i) {};
 }
 \foreach \i in {0,...,2}{
   \node[above left,inner sep=1pt,xshift=1pt,yshift=2pt] at (p\i) {$p_{\i}$};
 }
 \foreach \i in {3,4}{
   \node[below left,inner sep=1pt,xshift=1pt,yshift=-2pt] at (p\i) {$p_{\i}$};
 }
 \node[ink,above] at (1.55,.68) {$f$};
 \node[ink,above] at (4.4,1.66) {$e$};
\end{tikzpicture}
\caption{The graph $\Gamma$ for $t=2$. The heavy edges form a cycle
$P_0\cup E(Q)\cup P_3$, where $Q$ is a $v_0v_3$-path in $H$.
The other edges of $H$ are omitted.}\label{fig}
\end{figure}

Each $P_i=\delta_\Gamma(\{p_i\})$ is a bond since $\Gamma-p_i$
is connected. To retain the cuts $D_j$ while excluding the
individual $P_i$, we impose a parity condition on the shores of
a cut. Choose a nonempty set $Z\subseteq V(H)-T$ and put
$S_0=Z\cup\{p_0,\ldots,p_{2t}\}$. Let $S=S_0$ if $|S_0|$ is even
and $S=S_0\cup\{w\}$ otherwise. A cut $\delta_\Gamma(A)$ is
\emph{$S$-even} if $|A\cap S|$ is even, and \emph{$S$-odd} otherwise.
As $|S|$ is even, either shore gives the same parity.

Following Seymour~\cite[Section~10, p.~338]{Sey}, adjoin the
characteristic vector of $S$ as a new column $s$ to the binary
incidence matrix of $\Gamma$. Let $N$ be the matroid represented
by this matrix and put $M=N/s$. Since $S\ne\varnothing$, $s$ is a
nonloop. By Lemma~\ref{contract}, the edge columns modulo the line
spanned by $s$ represent $M$.
Its dual $M^*$ is the even cut matroid of the graft $(\Gamma,S)$
\cite{GP,GPW}. As in \cite[Section~2.3]{GPW}, an \emph{$S$-join}
is any edge set $F$ with $\partial F=S$. Seymour~\cite[p.~338]{Sey}
requires in addition that $F$ be a forest.

\begin{lemma}[{\cite[Section~2.3, Remark~7]{GPW}}, {\cite[Section~2.1, Remark~1]{GP}}]\label{cuts}
The cycle space of $M$ is
\begin{equation}\label{eq:cycle}
 \{F\subseteq E(\Gamma):\partial F=\varnothing
                         \text{ or }\partial F=S\}.
\end{equation}
The cocycles of $M$ are the $S$-even cuts of $\Gamma$, and the
cocircuits are the minimal nonempty $S$-even cuts.
\end{lemma}

For $X\subseteq E(\Gamma)$, let $\epsilon(X)=1$ if $X$ contains
an $S$-join and $\epsilon(X)=0$ otherwise. In the incidence matrix
the columns indexed by $X$ span $s$ precisely when $\epsilon(X)=1$.
In this case contraction lowers their rank by one. Together with~\eqref{eq:cycle}
this gives the following special case of two results of Slilaty
and Zaslavsky.

\begin{lemma}[Slilaty and Zaslavsky~{\cite[Theorems~8 and~10]{SZ}}]\label{rankform}
For every $X\subseteq E(\Gamma)$,
\begin{equation}\label{eq:rank}
 r_M(X)=r_{M(\Gamma)}(X)-\epsilon(X).
\end{equation}
The circuits of $M$ are the inclusion-minimal $S$-joins and the
edge sets of cycles of $\Gamma$ containing no $S$-join.
\end{lemma}

In the terminology of \cite[Section~4.5, Proposition~20]{SZ},
the binary vertex labelling $\mathbf 1_S$ has sum zero on the
connected graph $\Gamma$. It therefore defines the linear class
$\mathcal L$ of $S$-even bonds. This class is nontrivial since
each $P_i$ is $S$-odd. The component partition of $(V(\Gamma),X)$ is
\emph{cobalanced} \cite[Section~3.2]{SZ} if every bond disjoint
from $X$ is $S$-even. Each such bond separates whole components.
Thus the condition holds if every component meets $S$ evenly.
Conversely, the cut of a component meeting $S$ oddly is a disjoint
union of bonds by Lemma~\ref{boundary}. At least one of these bonds
is $S$-odd, since a union of disjoint $S$-even cuts is $S$-even
by Lemma~\ref{cuts}. By Lemma~\ref{boundary} applied to each
component, cobalance is therefore equivalent to $\epsilon(X)=1$.
Thus~\eqref{eq:rank} and \cite[Theorem~8]{SZ} give the same rank
on every set, so $M=J(\Gamma,\mathcal L)$ in the notation of~\cite{SZ}.

Every inclusion-minimal $S$-join is a forest, since deleting the
edges of a cycle preserves the boundary. Thus the $\mathcal L$-joins
of Slilaty and Zaslavsky~\cite[Section~3.4]{SZ} are precisely the
inclusion-minimal $S$-joins.

\begin{lemma}\label{rank}
Every $S$-join uses exactly one edge of each $P_i$. Moreover,
\[
 r(M)=|V(H)|+2t,\qquad M|E(H)=M(H).
\]
\end{lemma}
\begin{proof}
In an $S$-join the degree of $p_i$ is odd and at most two, so
it is one. In particular, no subset of $E(H)$ contains an $S$-join.
Thus~\eqref{eq:rank} gives $M|E(H)=M(H)$. Since $\Gamma$ is
connected and $|S|$ is even, Lemma~\ref{boundary} gives an $S$-join
in $\Gamma$. Applying~\eqref{eq:rank} to $E(\Gamma)$, we obtain
$r(M)=|V(\Gamma)|-2=|V(H)|+2t$.
\end{proof}

\begin{lemma}\label{cuttypes}
Every nonempty cocycle of $M$ disjoint from $E(H)$ either
consists of one edge from each $P_i$ or is the union of an even
number of pairs $P_i$. For distinct $i,j$, the set $P_i\cup P_j$
is a cocircuit \textup{(see also \cite[Theorem~2(2)]{SZ})}.
\end{lemma}
\begin{proof}
Let $\delta_\Gamma(A)$ be such a cocycle. Since $H$ is
connected, we may choose $A$ disjoint from $V(H)$. If $w\in A$,
then $v_i$ and $w$ lie on opposite shores, so exactly one edge
of each path $v_ip_iw$ belongs to the cut. If $w\notin A$, then
$A$ consists of vertices $p_i$, all in $S$. By Lemma~\ref{cuts},
$|A|$ is even, and the cut is the union of the corresponding pairs.

Now $P_i\cup P_j=\delta_\Gamma(\{p_i,p_j\})$ is $S$-even.
By the preceding description, no nonempty proper subset can be
a cocycle, since $2t+1\ge5$. Thus $P_i\cup P_j$ is a cocircuit.
\end{proof}

\begin{lemma}\label{circuits}
The circuits of $M$ containing $e,f$ are precisely
\[
 P_0\cup E(Q)\cup P_i\qquad(1\le i\le2t),
\]
where $Q$ is any $v_0v_i$-path in $H$. Each meets exactly one $D_j$,
and the intersection has size two.
\end{lemma}
\begin{proof}
Let $C$ be a circuit containing $P_0$. By Lemma~\ref{rank},
$C$ is not an $S$-join. Hence $C$ is the edge set of a cycle
of $\Gamma$ by Lemma~\ref{rankform}. At $w$ this cycle uses $b_0$
and one other edge $b_i$. Since each $p_j$ has degree two in
$\Gamma$, the only pairs used are $P_0$ and $P_i$, both in full.
The remaining edges form a $v_0v_i$-path in $H$.

Conversely, $P_0\cup E(Q)\cup P_i$ is the edge set of a cycle of
$\Gamma$. It misses every $P_h$ with $h\notin\{0,i\}$ and so
contains no $S$-join. Lemma~\ref{rankform} gives a circuit of $M$.
Its intersection with the unique $D_j$ containing $P_i$ is $P_i$,
and it misses all other $D_j$.
\end{proof}

\section{Proof of Theorem~\ref{small}}\label{smallsec}
In the construction of Section~\ref{construction}, take $t=2$ and
let $H=K_{3,3}$ with parts $\{v_0,v_1,v_2\}$ and $\{v_3,v_4,z\}$.
Then $Z=\{z\}$ and $S=\{z,p_0,p_1,p_2,p_3,p_4\}$.
By Lemma~\ref{rank}, $M$ has $9+10=19$ elements and rank $6+4=10$.
By Lemmas~\ref{cuttypes} and~\ref{circuits}, it remains to prove
that $M$ is $4$-connected.

\subsection{A binary representation}
\begin{lemma}\label{matrix}
The set $P$ is a basis of $M$. With respect to this basis, let
$A_i$ and $B_i$ be the unit vectors corresponding to $a_i$ and $b_i$,
respectively. The columns indexed by $E(H)$ are as follows, where
$0\le i\le2$.
\[
 \begin{array}{c|c}
 \text{edge}&\text{column}\\ \hline
 v_i v_j\quad(j=3,4)&A_i+B_i+A_j+B_j\\[2pt]
 v_i z&A_i+B_i+\displaystyle\sum_{h=0}^4 B_h .
 \end{array}
\]
\end{lemma}
\begin{proof}
The edges in $P$ form a tree on $V(\Gamma)-\{z\}$. Since $z\in S$,
no subset of $P$ has boundary $S$. By~\eqref{eq:rank},
$r_M(P)=10=|P|=r(M)$.

In the quotient representation of Section~\ref{construction},
$A_i+B_i$ represents the set $\{v_i,w\}$. Adding $A_j+B_j$ gives
the column of $v_iv_j$. The sum of the five columns $B_h$ represents
$\{w,p_0,\ldots,p_4\}$, which agrees with $\{w,z\}$ modulo the
characteristic vector of $S$. Adding $A_i+B_i$ to this sum gives
the column of $v_i z$.
\end{proof}

Order the basis as $a_0,b_0,\ldots,a_4,b_4$ and the remaining
elements as
\[
 v_0v_3,\ v_0v_4,\ v_1v_3,\ v_1v_4,\ v_2v_3,\ v_2v_4,\
 v_0z,\ v_1z,\ v_2z.
\]
By Lemma~\ref{matrix}, the resulting matrix is $[\,I_{10}\mid B\,]$,
where
\begin{equation}\label{eq:matrix}
 B=\left(\begin{array}{cc|cc|cc|ccc}
1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0\\
1 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 0 & 1 & 1 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1\\
0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1\\
0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 0\\
1 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 0\\
1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1\\
0 & 1 & 0 & 1 & 0 & 1 & 0 & 0 & 0\\
0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1
 \end{array}\right).
\end{equation}
For instance, in the column of $v_0z$ in~\eqref{eq:matrix} the
two occurrences of $B_0$ cancel, leaving ones in positions
$a_0,b_1,b_2,b_3,b_4$.

\subsection{The smallest circuits and cocircuits}

\begin{lemma}\label{smallcircuits}
The smallest circuits have size four. They are the nine $4$-cycles of $H$.
\end{lemma}
\begin{proof}
An $S$-join uses one edge from each of the five pairs. A cycle
of $\Gamma$ through $w$ uses two pairs and at least one edge of $H$.
By Lemmas~\ref{rankform} and~\ref{rank}, every circuit of size at
most four is therefore a cycle of $H$. Conversely, every cycle of
$H$ is a circuit since $M|E(H)=M(H)$. The shortest cycles of
$K_{3,3}$ have length four, and choosing two vertices in each part
gives $\binom32^2=9$ such cycles.
\end{proof}

\begin{lemma}\label{cogirth}
The smallest cocircuits have size four. They are the ten sets
$P_i\cup P_j$ with $i<j$ and the five stars $\delta_\Gamma(\{v_i\})$.
\end{lemma}
\begin{proof}
Let $D$ be a nonempty cocycle of size at most four. If $D$ is
disjoint from $E(H)$, then $D=P_i\cup P_j$ for some $i\ne j$ by
Lemma~\ref{cuttypes}. Otherwise $D\cap E(H)$ is a nonempty cut
of $H$. Deleting at most two vertices from $K_{3,3}$ leaves a
connected graph, so $|D\cap E(H)|\ge3$ by Lemma~\ref{edge}.

If $D$ misses $P$, the tree with edge set $P$ puts all vertices
except $z$ on the same shore. This gives the $S$-odd cut
$\delta_\Gamma(\{z\})$, contrary to Lemma~\ref{cuts}. Hence $D$
contains exactly three edges of $H$ and one edge of $P$. Every
three-edge cut of $H$ is a star. Indeed, if the smaller shore has
$b=2$ or $3$ vertices, it induces at most $b-1$ edges, so the cut
has size at least $3b-2(b-1)=b+2$.

Choose the shore $A$ of $D$ containing the centre of this star and
no other vertex of $H$. If $w\in A$, at least four paths $wp_iv_i$
cross the cut. Thus $w\notin A$. The centre cannot be $z$, since
then each path would contribute zero or two edges to $D$. If the
centre is $v_i$, the path $wp_iv_i$ accounts for the unique edge
of $D\cap P$. Hence $A$ is either $\{v_i\}$ or $\{v_i,p_i\}$.
Only the former meets $S$ evenly. Conversely, all five stars at
the $v_i$ are $S$-even, as are the ten unions of two pairs.
They are minimal since no nonempty cocycle has fewer than four
elements.
\end{proof}

\subsection{Four-connectivity}
Fix a partition $(X,Y)$ of $E(M)$. For $L\in\{X,Y\}$ put
$L_H=L\cap E(H)$ and $L_P=L\cap P$. Write $r_H=r_{M(H)}$.
By Lemmas~\ref{indep} and~\ref{cogirth}, we need only show that
$\lambda_M(X)\ge3$ when both $X$ and $Y$ contain circuits.
We determine when equality holds in order to classify the
$4$-separations.

Call $P_i$ a \emph{complete pair} in $L$ if $P_i\subseteq L$.
If $X$ contains an $S$-join, then $Y$ contains no complete pair,
since the join uses one edge of every pair.

\begin{lemma}\label{leaf}
If $Y$ contains no complete pair, then
\[
 r_M(Y)=|Y_P|+r_H(Y_H)-\epsilon(Y).
\]
\end{lemma}
\begin{proof}
Each edge of $Y_P$ has an end $p_i$ of degree one in
$(V(\Gamma),Y)$. Hence adjoining $Y_P$ to a maximal forest in $Y_H$
increases its size by $|Y_P|$ and gives a maximal forest in $Y$.
The result follows from~\eqref{eq:rank}.
\end{proof}

\begin{lemma}\label{intersect}
In the construction of Section~\ref{construction}, any two $S$-joins
have an edge in common.
\end{lemma}
\begin{proof}
Suppose that $J$ and $J'$ are disjoint $S$-joins. By Lemma~\ref{rank},
each contains exactly one edge of every $P_i$. Thus every edge at
$w$ belongs to exactly one of $J$ and $J'$, so
\[
 d_J(w)+d_{J'}(w)=d_\Gamma(w)=2t+1.
\]
But $\partial J=\partial J'=S$, so the two degrees on the left have
the same parity, a contradiction.
\end{proof}

\begin{lemma}\label{one}
Suppose that both sides contain circuits of $M$ and at least one
side contains no complete pair. Then $\lambda_M(X)\ge3$. Equality
forces one side to be the edge set of a $4$-cycle of $H$.
\end{lemma}
\begin{proof}
By Lemma~\ref{intersect}, at most one side contains an $S$-join.
If one does, let $Y$ be the other side. Since the join uses one
edge of each pair, $Y$ contains no complete pair. If neither side
contains an $S$-join, choose $Y$ with no complete pair.

In either case $Y$ contains neither an $S$-join nor a complete pair.
By Lemma~\ref{rankform}, a circuit in $Y$ is a cycle of $\Gamma$.
It lies in $H$, since a cycle through $w$ uses two complete pairs.
Thus $r_H(Y_H)\ge3$. Since $P$ is a basis, $r_M(X)\ge|X_P|$.
Using Lemma~\ref{leaf} with $\epsilon(Y)=0$ and $|P|=r(M)$, we obtain
\begin{equation}\label{eq:leaf}
 \lambda_M(X)=r_M(X)-|X_P|+r_H(Y_H)\ge3.
\end{equation}

Equality in~\eqref{eq:leaf} implies $r_M(X)=|X_P|$ and $r_H(Y_H)=3$.
The cycle in $Y_H$ has length four, since a cycle of length $\ell$
has rank $\ell-1$. Its four vertices induce just this cycle in
$K_{3,3}$, so any further edge would increase the rank. Thus $Y_H$
is the edge set of a $4$-cycle.

The two vertices off this cycle lie in opposite parts of $H$.
The edge joining them and the four edges from them to the cycle
form a spanning tree of $H$. Hence $X_H$ is a basis of
$M|E(H)=M(H)$ by Lemmas~\ref{boundary} and~\ref{rank}. In particular,
$r_M(X_H)=r_M(E(H))=5$. Since $X\cap E(H)=X_H$, monotonicity
and submodularity of rank~\cite[p.~21, (R2) and Lemma~1.3.1~(R3)]{B} give
\[
 r_M(X)\le r_M(X\cup E(H))
 \le r_M(X)+r_M(E(H))-r_M(X_H)=r_M(X).
\]
As $E(M)-Y_P=X\cup E(H)$, it follows that
$r_M(E(M)-Y_P)=r_M(X)=|X_P|$.
Since $Y_P\subseteq P$ is independent, we obtain
$\lambda_M(Y_P)=|Y_P|+|X_P|-10=0$.
Lemmas~\ref{indep} and~\ref{cogirth} now give $Y_P=\varnothing$.
Hence $Y=Y_H$.
\end{proof}

It remains to consider partitions with a complete pair on each
side. For $L\in\{X,Y\}$, let $I_L=\{i:P_i\subseteq L\}$.
In $(V(H),L_H)$ let $c_L$ count the components containing at least
one $v_i$ with $i\in I_L$. We count isolated vertices as components.
Put $\mu_L=|I_L|-c_L$.

\begin{lemma}\label{merge}
If $I_X$ and $I_Y$ are nonempty, then
\[
 r_M(L)=|L_P|+r_H(L_H)-\mu_L\qquad(L=X,Y).
\]
\end{lemma}
\begin{proof}
Each side is disjoint from a pair contained in the other, so neither
contains an $S$-join by Lemma~\ref{rank}. Both ranks are therefore
graphic by~\eqref{eq:rank}. Take a maximal forest of $(V(H),L_H)$
and add $w$ and the $p_i$ as isolated vertices. Each edge in $L_P$
whose mate lies on the other side adds a leaf at $p_i$.

Now add $a_i$ for every $i\in I_L$. Each joins an isolated $p_i$
to $v_i$. The component of $w$ still contains no vertex of $H$.
The corresponding edges $b_i$ join $w$ to $c_L$ distinct components.
Choose one such edge to each of them. Every remaining $b_i$ with
$i\in I_L$ would create a cycle. The complete pairs thus contribute
$|I_L|+c_L=2|I_L|-\mu_L$ to the rank.
\end{proof}

\begin{lemma}\label{twofull}
Suppose both sides contain circuits and both contain complete pairs.
Then $\lambda_M(X)\ge3$. At equality one side has the form
$P_i\cup P_j\cup\{v_iv_j\}$ with $v_iv_j\in E(H)$.
\end{lemma}
\begin{proof}
Since $|P|=r(M)$ and $r_H(E(H))=5$, Lemma~\ref{merge} gives
\begin{equation}\label{eq:both}
 \lambda_M(X)=5+\lambda_{M(H)}(X_H)-\mu_X-\mu_Y .
\end{equation}
There are five pairs and $c_X,c_Y\ge1$, so
\[
 \mu_X+\mu_Y\le |I_X|+|I_Y|-2\le3.
\]
Since $P$ is independent and both sides contain circuits, both
$X_H$ and $Y_H$ are nonempty. As $H=K_{3,3}$ is $3$-connected
and has girth four, $M(H)$ is $3$-connected by Lemma~\ref{graphic}.
Thus $\lambda_{M(H)}(X_H)\ge1$, with equality only if one of
$X_H,Y_H$ has size one. Hence~\eqref{eq:both} gives
$\lambda_M(X)\ge5+1-3=3$.

Suppose $\lambda_M(X)=3$. Then $\lambda_{M(H)}(X_H)=1$ and
$\mu_X+\mu_Y=3$. Thus no pair is split and $c_X=c_Y=1$.
By symmetry, we may assume that $X_H$ consists of a single edge.
Since $X$ contains no $S$-join, a circuit in $X$ is a cycle
of $\Gamma$. It must use the sole edge of $X_H$ and two complete
pairs $P_i,P_j$. Thus the edge is $v_iv_j$. The end in $H$ of
any further complete pair in $X$ would be isolated in $(V(H),X_H)$,
contrary to $c_X=1$. Hence $X=P_i\cup P_j\cup\{v_iv_j\}$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{small}]
\renewcommand{\qedsymbol}{$\blacksquare$}
If one side of a partition is independent, Lemmas~\ref{indep}
and~\ref{cogirth} give the required bound. Otherwise both sides
contain circuits. If one side contains no complete pair, apply
Lemma~\ref{one}. If each side contains a complete pair, apply
Lemma~\ref{twofull}. Thus $M$ is $4$-connected, and the theorem
follows from Lemmas~\ref{cuttypes} and~\ref{circuits}.
\end{proof}

\subsection{Four-separations and circuits through \texorpdfstring{$e,f$}{e and f}}

\begin{proposition}\label{exact}
The matroid $M$ has exactly $30$ unordered $4$-separations.
Their smaller sides are listed below.
\begin{center}\normalfont
\begin{tabular}{lrr}
\toprule
Smaller side & Size & Number\\
\midrule
$P_i\cup P_j$ with $i<j$ & 4 & 10\\
$\delta_\Gamma(\{v_i\})$ & 4 & 5\\
Edge set of a $4$-cycle in $H$ & 4 & 9\\
$P_i\cup P_j\cup\{v_iv_j\}$ with $v_iv_j\in E(H)$ & 5 & 6\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
Let $(X,Y)$ be a $4$-separation. By $4$-connectivity,
$\lambda_M(X)=3$. If one side is independent, it is one of the
fifteen cocircuits in the first two rows by Lemmas~\ref{indep}
and~\ref{cogirth}. If both sides contain circuits, the equality
cases in Lemmas~\ref{one} and~\ref{twofull} give the last two rows.

Conversely, a four-element circuit has rank three and a four-element
cocircuit has dual rank three. Thus each set $X$ in the first three
rows satisfies $\lambda_M(X)\le3$ by Lemma~\ref{dual}.
A set $X$ in the last row is a cycle of $\Gamma$ missing three
pairs. Hence it is a circuit of $M$ by Lemmas~\ref{rankform}
and~\ref{rank}. By Lemma~\ref{cuttypes}, it contains the cocircuit
$P_i\cup P_j$.
It follows that $r_M(X)=4$ and $r_{M^*}(X)\le4$, so
$\lambda_M(X)\le4+4-5=3$.

All these sets have complements of size at least four. The first
three counts follow from Lemmas~\ref{cogirth} and~\ref{smallcircuits}.
The last row has one set for each of the six edges of $H$ with
both ends in $T$.
\end{proof}
\begin{corollary}\label{count}
In this example there are exactly $36$ circuits containing $e,f$.
Of these, $18$ meet $D_1$ and $18$ meet $D_2$.
\end{corollary}
\begin{proof}
By Lemma~\ref{circuits} it suffices to count $v_0v_i$-paths
in $H$ for $1\le i\le4$. For $i=1,2$ the ends lie in the same part.
There are three paths of length two and six of length four. In
a path of length four the middle vertex is forced, and the other
two internal vertices can be chosen in $3\cdot2$ orders.

For $i=3,4$ the ends lie in opposite parts. There is one path of
length one, $2\cdot2$ paths of length three and $(2!)^2$ paths of
length five. These exhaust the possible lengths, since $H$ is
bipartite and has six vertices. Each $i$ therefore gives nine
circuits. Those for $i=1,2$ meet $D_1$ and those for $i=3,4$
meet $D_2$.
\end{proof}

\section{Proof of Theorem~\ref{large}}\label{family}

We choose $H$ so that every circuit of $M$ uses at least $q$ edges
of $H$. For cycles through $w$ this requires the vertices of $T$
to be far apart in $H$. We choose them on a shortest cycle.

\begin{lemma}[Diestel~{\cite[Corollary~11.2.3]{Di}}]\label{exist}
For any integers $k\ge2$ and $g\ge3$ there exists a finite simple
$k$-connected graph of girth at least $g$.
\end{lemma}

\begin{lemma}[Hammack, Imrich and Klav\v zar~{\cite[Proposition~3.3]{HIK}}]\label{isometric}
If $C$ is a shortest cycle of a graph $H$, then
$d_H(x,y)=d_C(x,y)$ for all $x,y\in V(C)$.
\end{lemma}

Fix integers $t\ge2$ and $q\ge4$. By Lemma~\ref{exist}, there is a
$q$-connected graph $H$ of girth at least $(2t+3)q$. Let $C$ be a
shortest cycle of $H$. Number its vertices consecutively from zero
and let $v_i$ be the vertex in position $iq$ for $0\le i\le2t$.
The first $2t$ arcs between consecutive chosen vertices on $C$
have length $q$ and the last has length $|E(C)|-2tq\ge3q$.
Thus Lemma~\ref{isometric} gives
\begin{equation}\label{eq:distance}
 d_H(v_i,v_j)\ge q\qquad(0\le i<j\le2t).
\end{equation}
Put $T=\{v_0,\ldots,v_{2t}\}$. Since
$|V(H)-T|\ge(2t+3)q-(2t+1)\ge2q$, we may choose a set $Z$ of
$2q$ vertices outside $T$. Construct $\Gamma$, $S$ and $M$ as in
Section~\ref{construction}. Since $|Z|$ is even, we have
$S=Z\cup\{p_0,\ldots,p_{2t},w\}$.

\begin{lemma}\label{girth}
Every circuit of $M$ contains at least $q$ edges of $H$.
\end{lemma}
\begin{proof}
Let $F$ be a circuit. If $F$ is an $S$-join, every vertex of
$Z$ has odd degree in $F$. As $Z$ is disjoint from $T$, every
edge incident with a vertex of $Z$ belongs to $H$. Summing the
degrees over $Z$ gives $2|F\cap E(H)|\ge |Z|=2q$.

Otherwise $F$ is a cycle of $\Gamma$ by Lemma~\ref{rankform}.
If it lies in $H$, the assertion follows from the girth of $H$.
If it leaves $H$, it uses a vertex $p_i$ and hence passes through
$w$, since $p_i$ has degree two. Its edges in $H$ form a path between
two distinct vertices of $T$, of length at least $q$ by~\eqref{eq:distance}.
\end{proof}

\begin{lemma}\label{cyclic}
The matroid $M$ is cyclically $q$-connected and $4$-connected.
\end{lemma}
\begin{proof}
By Lemma~\ref{edge} applied to the vertex stars, $\delta(H)\ge q$.
Thus $H-E(C)$ has minimum degree at least $q-2\ge2$ and contains
a cycle by \cite[Proposition~1.3.1]{Di}.
This cycle and $C$ give two disjoint circuits of $M$ by Lemma~\ref{rank}.

Let $(X,Y)$ be a partition of $E(M)$. Suppose first that each
side contains a circuit. By Lemma~\ref{girth}, each side contains
at least $q$ edges of $H$. Since $H$ is $q$-connected and has
girth at least $q$, Lemma~\ref{graphic} implies that $M(H)$ is
$q$-connected. By Lemma~\ref{rank}, $M|E(H)=M(H)$. Applying
Lemma~\ref{minor} with $A=E(H)$, we obtain
\[
 \lambda_M(X)\ge\lambda_{M(H)}(X\cap E(H))\ge q-1.
\]
Thus $M$ is cyclically $q$-connected.

If a cocircuit $D$ meets $E(H)$, then $D\cap E(H)$ is a nonempty
cut of $H$ by Lemma~\ref{cuts}, so $|D|\ge q$ by Lemma~\ref{edge}.
If $D$ misses $E(H)$, then $|D|\ge4$ by Lemma~\ref{cuttypes}.
Consequently, if $X$ is independent, Lemma~\ref{indep} gives
$\lambda_M(X)\ge\min\{3,|X|\}$, and the same bound holds with
$X$ and $Y$ interchanged. Since $q-1\ge3$, these inequalities
prove that $M$ is $4$-connected.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{large}]
\renewcommand{\qedsymbol}{$\blacksquare$}
By Lemmas~\ref{girth} and~\ref{cyclic}, $M$ has girth at least $q$,
is $4$-connected and is cyclically $q$-connected. The sets
$D_1,\ldots,D_t$ are pairwise disjoint four-element cocircuits by
Lemma~\ref{cuttypes}, and every circuit through $e,f$ meets exactly
one of them by Lemma~\ref{circuits}.
\end{proof}

For $q\ge5$ no $4$-separation can have a circuit on each side.
This determines all the $4$-separations of $M$.

\begin{proposition}\label{separations}
For $q\ge5$ the $4$-separations of the matroid constructed above
are exactly the partitions with one side $P_i\cup P_j$, $i\ne j$.
\end{proposition}
\begin{proof}
Let $(X,Y)$ be a $4$-separation. Then $\lambda_M(X)=3$.
Since $q-1\ge4$, Lemma~\ref{cyclic} implies that one side, say
$X$, is independent. By Lemma~\ref{indep} and the cocircuit bound
in the proof of Lemma~\ref{cyclic}, $X$ is a four-element cocircuit.
It cannot meet $E(H)$, since every nonempty cut of $H$ has size at
least $q$. As $2t+1\ge5$, Lemma~\ref{cuttypes} gives $X=P_i\cup P_j$
for some $i\ne j$.

Conversely, $P_i\cup P_j$ is a cocircuit by Lemma~\ref{cuttypes}
and is independent by Lemma~\ref{girth}. Its dual rank, and hence
its connectivity, is three by Lemma~\ref{dual}. Its complement
contains $E(H)$ and so has at least four elements.
\end{proof}

\paragraph*{Funding.}
The author was supported in part by the National Natural Science
Foundation of China (Grant No.~12371350).

\clearpage
\section*{Statement on Contributions and AI Use}
The author initiated and coordinated this research, provided the
background on long cycles, and supplied the relevant references.
The entire introduction grew out of a series of discussions between
the author and GPT~6.3 Astra. The model made the mathematical
discoveries, devised the proofs, and wrote the manuscript.
The author claims no personal credit for the discoveries or the proofs.

\end{document}